%% file: c137_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{%
  \usepackage{newtxtext,newtxmath}%
}{%
  \usepackage{txfonts}%
  \PackageWarningNoLine{C137}{NewTX unavailable; using TX Times-style fallback}%
}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Identifying symmetric matrices from anonymous spectra and a correlated scalar},pdfauthor={Mark Gladden},pdfsubject={C137 / D50D-MX003-07}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\supp}{supp}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\calL}{\mathcal L}
\newcommand{\calP}{\mathcal P}
\newcommand{\calD}{\mathcal D}

\title{Identifying symmetric matrices from anonymous spectra\\and a correlated scalar}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study a real symmetric zero-diagonal matrix $A$ through the spectra of $A+\diag X$, with the realized perturbation coordinates hidden. A correlated protocol records two complete unordered spectra, for masks $X$ and $Y$, together with the scalar $R_A=\tr\!\bigl((A+\diag((X-Y)/\sqrt2))^2\bigr)$. We prove that equality of the joint observation supports identifies $A$ up to permutation and diagonal sign conjugation. The input-pair laws may differ and need only have full support. For a common independent Gaussian model, equality of probability laws is equivalent to the same matrix relation. The identity $2(R_A-\tr A^2)=\|X-Y\|^2$ exposes latent distances. Finite analytic inverse branches turn the resulting anonymous distance sets into one coherent local isometry; determinant identities then recover the matrix. We also give two sufficient criteria using the joint law of four statistics of a single Gaussian spectral snapshot: distinct squared row strengths, or equal strengths with separating deletion profiles. Universal single-snapshot identification is left unresolved. These are exact-information results; no quantitative stability, finite-sample, or efficient reconstruction guarantee is proved.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:introduction}
A single spectrum leaves much of a symmetric matrix undetermined. Repeated diagonal perturbations provide more information, even when their realized values are not retained. We ask what the resulting spectral data determine about the fixed interaction matrix. Here \emph{anonymous} means that the perturbation mask is hidden from the observer; the ordinary absence of eigenvalue labels is handled by characteristic-polynomial coefficients. The physical coordinate basis remains fixed throughout the experiment.

Our main result gives universal identification for one specified correlated protocol. The apparatus reuses two realized masks at the same sites and forms their coordinatewise difference. Two full spectral readings and one trace-square reading, kept together by trial, determine the matrix up to the unavoidable coordinate permutation and diagonal sign gauge. The theorem uses only the support of the joint observation, so it permits arbitrary, even different, full-support input laws for the two compared matrices. The Gaussian law version is a corollary.

The central difficulty is recovering a coherent correspondence between hidden inputs. A spectral inverse fiber can contain several points that are not permutations of one mask; the explicit three-dimensional example in Section~\ref{sec:model} illustrates this. Our argument passes from observation support to finite cross-fiber distance sets, then uses analyticity to obtain a single same-branch distance identity. A local isometry and the leading determinant polynomial align the physical coordinates. The final reconstruction from labelled principal minors is classical. This observation-to-alignment step is the contribution to which the universal theorem is directed.

A second part of the paper asks what the unaugmented Gaussian snapshot law already determines. Two sufficient criteria use the joint law of $(\tr H,\tr H^2,\tr H^3,\det H)$: distinct squared row strengths, and constant strengths with separating deletion profiles. Their labelling mechanisms differ, and neither settles identification on the entire exceptional locus. An exact regular-graph example distinguishes the snapshot laws even when ordinary and corresponding one-vertex-deleted spectra coincide.

\subsection*{Relation to earlier work}
Random spectral identification has a substantial history. Gr\"unbaum's diagonal-noise announcement recovers a mean potential for a fixed discrete Laplacian~\cite[Theorem I]{grunbaumfactor1976}; his separate $3\times3$ study uses Gaussian noise in all matrix entries~\cite{grunbaum1976}. Here the unknown is the symmetric interaction matrix, and the main result uses the stated correlated support. Classical additive inverse eigenvalue theory supplies the finite fibers: Alexander gives a degree-theoretic proof of Friedland's result~\cite{alexander1978}, and Cobb, Faust, and Kretschmer give a modern algebraic treatment~\cite{cobb2026}. Those results assume the off-diagonal matrix is given.

The geometric step has related precedents. Marked metric-measure reconstruction uses full marked distance-matrix distributions~\cite{depperschmidt2011}; Boutin and Kemper study unlabelled finite distance data~\cite{boutin2004}; Singer and Coifman extract latent geometry from stochastic covariances~\cite{singer2008}. Our two-point support argument instead relies on finite analytic spectral fibers. The finite-choice coherence mechanism also has a precedent in the Gaussian symmetrization argument of Br\'adler et al.~\cite{bradler2021}, whose complete graph invariants concern a different, covariance-based observation channel. Equality of arbitrary polynomial Gaussian laws cannot by itself be replaced by an orthogonal change of variables~\cite{grunbaum1975}.

The principal-minor endpoint follows the established circuit and sign-conjugacy theory~\cite{engel1980,rising2015}. Determinantal multiaffine polynomials have a broader algebraic characterization~\cite{alahmadieh2024}, and recovery from approximate labelled minors has its own quantitative theory~\cite{brunel2024}. These results begin after the alignment problem addressed here. We use them as context and attribution, without transferring their algorithmic or stability guarantees to anonymous spectral data.

Sections~\ref{sec:model}--\ref{sec:proof} state and prove the correlated theorem. Section~\ref{sec:compression} explains the role of the scalar, and Section~\ref{sec:snapshot} gives the snapshot criteria. Their complete proofs appear in Appendices~\ref{app:generic}--\ref{app:equal}; the technical compression identities and exact example data are retained in Appendices~\ref{app:compression}--\ref{app:examples}.

\section{Observation models and universal rigidity}\label{sec:model}
Throughout, $n$ is a positive integer and all compared matrices $A,B\in\R^{n\times n}$ are real symmetric with zero diagonal. All spectra include multiplicity. For any observed matrix $H$, write $T_j=\tr H^j$. Let
\begin{equation}\label{eq:definitions}
\begin{aligned}
H_A(d)&=A+\diag d, & q_A&=\tr A^2,\\
\det(zI-H_A(d))&=z^n+\sum_{k=1}^n c_{A,k}(d)z^{n-k}.
\end{aligned}
\end{equation}
Write $c_A(d)=(c_{A,1}(d),\ldots,c_{A,n}(d))$. Coefficient coordinates and unordered real spectra carry the same information: the coefficient map from nondecreasing eigenvalue lists is a homeomorphism onto the real-rooted coefficient locus. We use coefficients to avoid choosing eigenvalue labels. Neither the coordinates of $d$ nor a correspondence between eigenvalues in different trials is observed.

For a square matrix $M$, write $\chi_M(z)=\det(zI-M)$; for a spectrum $\lambda$, put $s_k(\lambda)=\sum_\alpha\lambda_\alpha^k$. The notation $A[S]$ retains the indices in $S$, whereas $A_{\widehat S}$ deletes them. The empty determinant is one.

The unavoidable equivalence is
\begin{equation}\label{eq:equivalence}
A\sim B\quad\Longleftrightarrow\quad B=P\Sigma A\Sigma P^{\mathsf T},
\end{equation}
where $P$ is a permutation matrix and $\Sigma=\diag(s_i)$ with $s_i\in\{-1,1\}$. Sign conjugation commutes with diagonal perturbations. Permutations relabel the perturbation coordinates. If both matrices are entrywise nonnegative, this equivalence is ordinary permutation similarity.

\subsection{The correlated protocol}
In each trial choose a pair $(X,Y)\in\R^{2n}$ and form
\begin{equation}\label{eq:three-operators}
H_A(X),\qquad H_A(Y),\qquad
H_A\bigl((X-Y)/\sqrt2\bigr).
\end{equation}
Record the complete spectra of the first two matrices and
\begin{equation}\label{eq:raw-scalar}
R_A=\tr\!\left[H_A\bigl((X-Y)/\sqrt2\bigr)^2\right]
\end{equation}
for the third. The outputs must remain grouped by trial. The vectors $X$ and $Y$ are absent from the recorded data, but the apparatus must reuse and subtract the realized patterns at the same physical sites. This mask-reuse control is an explicit experimental resource. Thus the protocol assumes control of a perturbation pattern without disclosing its coordinates in the data. The first and second spectra retain their roles within the trial; no eigenvalue matching is supplied.

For an input-pair law $\eta$, write
\begin{equation}\label{eq:protocol-law}
\calP_{A,\eta}=\Law_\eta\bigl(c_A(X),c_A(Y),R_A\bigr).
\end{equation}
\begin{figure*}[t]
\centering\includegraphics[width=0.9\textwidth]{figures/correlated_protocol.pdf}
\caption{The correlated observation protocol. The same realized masks are reused at the same physical sites. Neither mask is recorded, but the two complete spectra and the scalar are grouped by trial. The third scalar's marginal is not the identifying resource; its joint relation to the spectra exposes latent distances.}\label{fig:protocol}
\end{figure*}

Full support means that every nonempty open subset of $\R^{2n}$ has positive $\eta$-probability. It does not require a density or independent coordinates.

\begin{theorem}[Rigidity of the observation support]\label{thm:main}
Let $A,B$ be real symmetric zero-diagonal matrices of the same positive order. Let $\eta_A,\eta_B$ be arbitrary input-pair laws with full support on $\R^{2n}$. Then
\begin{equation}\label{eq:main-equivalence}
\supp\calP_{A,\eta_A}=\supp\calP_{B,\eta_B}
\quad\Longleftrightarrow\quad A\sim B.
\end{equation}
\end{theorem}

\begin{corollary}[Gaussian probability laws]\label{cor:gaussian}
Fix $v>0$, and use independent $X,Y\sim N(0,vI_n)$ for both matrices. Equality of the joint laws of the two spectra and $R_A$ is equivalent to $A\sim B$. For nonnegative $A,B$, it is equivalent to graph or weighted-matrix isomorphism by a coordinate permutation.
\end{corollary}

The theorem imposes no condition on connectivity, nonzero edge weights, squared row strengths, automorphisms, or the unperturbed spectrum. Its generality concerns the fixed matrix $A$. The proof selects a regular perturbed output, which exists even when $A$ itself is highly degenerate.

The law converse in Corollary~\ref{cor:gaussian} uses a common input law invariant under simultaneous coordinate permutations. Arbitrary full-support laws give the support equivalence in Theorem~\ref{thm:main}, but they need not give the same output probabilities. A finite number of readings per trial also does not mean a finite number of trials: the theorem assumes the exact joint law or its complete support.

\paragraph{Why a fiber is not a set of relabelled masks.}
For the fixed matrix and input
\begin{equation}\label{eq:fiber-example}
A=\begin{pmatrix}0&1&2\\1&0&3\\2&3&0\end{pmatrix},
\qquad d=(0,10,30),
\end{equation}
the spectral fiber consists of six regular real inverse points, only one a permutation of $d$. This retained example is specified exactly in Appendix~\ref{app:fiber-visual}. It explains why a proof must derive a coherent branch match; it does not exhibit two matrices with equal observation laws.

\begin{table*}[t]
\centering\small
\caption{Observation assumptions and established conclusions. All identifiability statements concern exact probability laws or supports. Failure of a listed sufficient condition is not evidence of equal laws.}\label{tab:channels}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Data retained & Additional assumptions & Conclusion \\
\midrule
Two spectra and the correlated scalar, grouped by trial & Full support of the latent pair; exact difference-mask reuse & Universal support rigidity, Theorem~\ref{thm:main}. A common permutation-invariant input law also gives the law converse. \\
One Gaussian snapshot: $(T_1,T_2,T_3,\det H)$ & Known positive variance; pairwise distinct squared row strengths & Signed-permutation rigidity, Theorem~\ref{thm:generic}. The condition is generic for real weights, but excludes every nontrivial simple graph. \\
The same four snapshot statistics & Equal strengths; separating subset sums of deletion profiles & Signed-permutation rigidity, Theorem~\ref{thm:equal}. For nonnegative comparators, distinct singleton and pair sums suffice. \\
One complete Gaussian spectral snapshot & Known positive variance; no additional matrix condition & Universal identification is unresolved by these results. The other rows do not settle it. \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Proof of universal rigidity}\label{sec:proof}
The proof has four transitions: support gives distance sets; analyticity fixes one branch correspondence; distance preservation gives an affine isometry; the determinant polynomial reduces it to the stated matrix gauge. Only the second transition has the accepted Lean coverage described in Section~\ref{sec:verification}. For $n=1$, the only matrix is $A=0$. Assume henceforth $n\ge2$.

\subsection{The observable distance}
The zero diagonal gives the pointwise identity
\begin{equation}\label{eq:radial}
\tr H_A(d)^2=q_A+\norm{d}^2.
\end{equation}
Consequently,
\begin{equation}\label{eq:distance}
R_A=q_A+\tfrac12\norm{X-Y}^2,\qquad
\Delta=2(R_A-q_A)=\norm{X-Y}^2.
\end{equation}
Full input support implies $\inf\supp R_A=q_A$: all readings are at least $q_A$, and inputs arbitrarily close to $X=Y$ occur in the support. The boundary point need not have positive probability. Thus equal observation supports first give $q_A=q_B$, and then give equality after replacing $R$ by the observable $\Delta$.

\subsection{Finite analytic inverse charts}
Newton's identity and \eqref{eq:radial} give
\begin{equation}\label{eq:properness}
c_{A,1}(d)^2-2c_{A,2}(d)=q_A+\norm{d}^2.
\end{equation}
The inverse image of a compact coefficient set is therefore closed and bounded. Hence $c_A:\R^n\to\R^n$ is proper.

The degree-$k$ homogeneous part of $c_{A,k}$ is $(-1)^k e_k(d)$, where $e_k$ is the elementary symmetric polynomial. It follows that the degree-$n(n-1)/2$ part of $\det Dc_A$ is, up to sign,
\begin{equation}\label{eq:vandermonde}
\prod_{i<j}(d_i-d_j).
\end{equation}
In particular, for every fixed $A$ the Jacobian determinant is not the zero polynomial. Some inputs may still be critical. This elementary argument is enough for the real local geometry used here; the stronger classical complex-fiber count is discussed in Appendix~\ref{app:conditional}~\cite{alexander1978,cobb2026}.

Let $C_A$ be the set of critical values. It is closed because the critical-point set is closed and $c_A$ is proper; it has measure zero by Sard's theorem. At a regular value in the image, the fiber is compact and discrete, hence finite. The analytic inverse-function theorem supplies a branch around each fiber point. Shrinking to one ball makes these branches exhaustive: otherwise a sequence of additional preimages over outputs converging to its center would, by properness, converge to an unlisted point of the central fiber.

\subsection{Distance sets from support equality}
Consider
\begin{equation}\label{eq:psi}
\Psi_A(d,e)=\bigl(c_A(d),c_A(e),\norm{d-e}^2\bigr).
\end{equation}
This map is proper, since its first two coordinates bound both inputs. For a continuous proper map and a full-support input law, the support of the pushforward is exactly the image. Every neighborhood of an image point has a nonempty open preimage, and properness makes the image closed.

The hypothesis of Theorem~\ref{thm:main}, together with \eqref{eq:distance}, now gives
\begin{equation}\label{eq:equal-images}
\Psi_A(\R^{2n})=\Psi_B(\R^{2n}).
\end{equation}
Projection gives the same coefficient image for $A$ and $B$. A regular point of $c_A$ supplies a nonempty open subset of that common image. Removing $C_A\cup C_B$ leaves a common regular value. Choose a small connected open ball $U$ about it, contained in the common image and avoiding both critical-value sets. Over $U$ write the complete inverse branches as
\begin{equation}\label{eq:branches}
a_1,\ldots,a_r:U\to\R^n,\qquad
b_1,\ldots,b_s:U\to\R^n.
\end{equation}
They are real analytic, satisfy $c_A\circ a_i=c_B\circ b_j=\mathrm{id}_U$, and exhaust the full preimages of $U$. Distinct branches have distinct values at each output. The neighborhoods can be chosen disjoint before shrinking $U$; properness excludes any remaining preimages.

For $u,w\in U$, define the finite cross-fiber squared-distance set
\begin{equation}\label{eq:decks}
\calD_A(u,w)=\bigl\{\norm{a_i(u)-a_\ell(w)}^2:i,\ell\bigr\}.
\end{equation}
Exhaustiveness of the branches gives the support-slice identity
\[
\calD_A(u,w)=\{\delta:(u,w,\delta)\in\Psi_A(\R^{2n})\}.
\]
Equation~\eqref{eq:equal-images} therefore gives $\calD_A(u,w)=\calD_B(u,w)$ for every pair. This is a slice of the closed attainable support. It is not a claim that exact continuously distributed output pairs are observed as atoms. Multiplicities, branch labels, and conditional probabilities have not been recovered or assumed.

\subsection{A coherent analytic match}
The following lemma isolates the bridge between anonymous observations and a local geometric correspondence.

\begin{lemma}[Finite analytic distance matching]\label{lem:matching}
Let $U\subset\R^n$ be nonempty, connected, and open. Let $a:U\to\R^n$ and $b_1,\ldots,b_s:U\to\R^n$ be real analytic, with the $b_j(u)$ pairwise distinct for each $u$. If, for every $u,w\in U$,
\begin{equation}\label{eq:pointwise-cover}
\norm{a(u)-a(w)}^2\in
\bigl\{\norm{b_j(u)-b_k(w)}^2:j,k\bigr\},
\end{equation}
then one fixed $j$ satisfies
\begin{equation}\label{eq:coherent-match}
\norm{a(u)-a(w)}=\norm{b_j(u)-b_j(w)}
\quad(u,w\in U).
\end{equation}
\end{lemma}

\begin{proof}
On the connected open set $U\times U$, put
\[
\begin{aligned}
K(u,w)&=\norm{a(u)-a(w)}^2,\\
L_{jk}(u,w)&=\norm{b_j(u)-b_k(w)}^2.
\end{aligned}
\]
These are analytic squared norms. Pointwise coverage gives
\begin{equation}\label{eq:analytic-product}
\prod_{j,k}\bigl(K-L_{jk}\bigr)=0
\quad\hbox{on }U\times U.
\end{equation}
Analytic functions on a connected open real domain have no zero divisors. Indeed, if one factor is nonzero at a point, it is nonzero on a neighborhood; the other factor vanishes there and hence everywhere by the identity principle. Finite induction applied to \eqref{eq:analytic-product} gives $K=L_{jk}$ identically for a fixed pair $(j,k)$. This is a multivariable argument; no isolated-zero assertion is used. On the diagonal $u=w$, it yields $b_j(u)=b_k(u)$, hence $j=k$. Taking nonnegative square roots proves \eqref{eq:coherent-match}.
\end{proof}

Apply the lemma to any one $A$-branch $a_i$. Equality of the sets in \eqref{eq:decks} provides its hypothesis. Distances may coincide or cross; the proof needs neither a generic distance condition nor an analytic selector. This lemma, including analyticity of the actual squared-distance functions and the direct implication from equal distance sets, is the accepted Lean component described in Section~\ref{sec:verification}.

\subsection{From one local isometry to the matrix}
Fix the branch pair supplied by Lemma~\ref{lem:matching}. The open set $V=a_i(U)$ carries the distance-preserving map
\[
T=b_j\circ c_A:V\longrightarrow\R^n.
\]
Choose $d_0,\ldots,d_n\in V$ affinely independent. Equal pairwise distances give equal Gram matrices for their difference vectors and the corresponding image vectors. Thus an orthogonal $Q$ and a vector $h$ map all these anchors correctly. For any $d\in V$, distances to the $n+1$ anchors determine its image uniquely: subtract the squared-distance equation for anchor $0$ from each of the other $n$ equations. Therefore
\begin{equation}\label{eq:affine}
T(d)=Qd+h\quad(d\in V).
\end{equation}

Since $c_A(d)=c_B(T(d))$ on $V$, polynomial continuation yields
\begin{equation}\label{eq:global-polynomial}
\det(zI-A-\diag d)
=\det(zI-B-\diag(Qd+h))
\end{equation}
for all real $z,d$. The parts of total degree $n$ in $(z,d)$ are
\begin{equation}\label{eq:top-product}
\prod_{i=1}^n(z-d_i)=\prod_{i=1}^n(z-(Qd)_i).
\end{equation}
Unique factorization into linear factors monic in $z$ forces the rows of $Q$ to be the coordinate functionals in some order. Hence $Q=P$ is an ordinary permutation. Comparing trace squares in \eqref{eq:global-polynomial} gives
\[
q_A+\norm{d}^2=q_B+\norm{Pd+h}^2.
\]
The coefficient linear in $d$ is $2P^{\mathsf T}h$, so $h=0$.

Set $\widetilde B=P^{\mathsf T}BP$. The aligned determinant identity recovers all corresponding principal minors. Explicitly, for $S\subseteq[n]$,
\begin{equation}\label{eq:minor-coefficient}
\left[\prod_{i\in S}d_i\right]\det(zI-A-\diag d)
=(-1)^{|S|}\det(zI-A_{\widehat S}),
\end{equation}
Evaluating the remaining polynomial at $z=0$ gives every principal determinant. The symmetric principal-minor equivalence theorem~\cite[Theorem 3.14]{rising2015} implies $\widetilde B=\Sigma A\Sigma$.

For completeness, its real zero-diagonal endpoint can be seen directly. Order-two minors determine edge magnitudes and their zero support. On an induced chordless cycle, the only determinant terms not determined by these magnitudes are the two oriented full-cycle terms, with combined contribution $2(-1)^{k-1}$ times the cycle edge product. Thus corresponding minors fix every chordless-cycle sign. Splitting cycles along chords fixes every cycle sign. A spanning forest then determines vertex signs that align all edges, component by component. No nonzero-entry or connectivity hypothesis is needed.

This proves the forward direction of Theorem~\ref{thm:main}. Conversely, if $B=P\Sigma A\Sigma P^{\mathsf T}$, use masks $Pd,Pe$ for $B$. Conjugation gives the same two spectra and scalar, so the attainable images coincide. Full support gives equality of supports. A common permutation-invariant input-pair law gives equality of laws, proving Corollary~\ref{cor:gaussian}. If both matrices are nonnegative, equality of the aligned edge magnitudes already gives ordinary permutation similarity. \qed

\section{The role of the correlated readout}\label{sec:compression}
For independent $X,Y\sim N(0,vI_n)$, all three masks in~\eqref{eq:three-operators} have the same Gaussian marginal distribution. The scalar marginal is simply $R_A=q_A+v\chi_n^2$. Its useful feature is its same-trial relation to the two spectra: after recovering $q_A$, it gives the distance in~\eqref{eq:distance}. A fresh independent third mask supplies no such distance, and separately retained marginal lists discard the required grouping.

The proof uses the \emph{set} of all attainable distances over every pair of regular spectral outputs. Multiplicities and conditional weights are unnecessary for this step. Two natural averages can hide this structure: on a vertex-transitive matrix, the conditional mean distance is determined by the two marginal spectra; a distance-tilted product of two characteristic polynomials reduces to a second-replica statistic of one snapshot law. Appendix~\ref{app:compression} gives both exact identities, including the known matching-polynomial connection~\cite{bradlerduality2019}.

These controls explain the datum used in our proof. They do not establish a strict identification advantage over the full snapshot law, a minimal number of readings, or the necessity of the scalar. The next section gives two mechanisms that already identify matrices from a single-snapshot law.

\section{What one Gaussian snapshot already determines}\label{sec:snapshot}
Now use only $H=A+\diag D$, with independent $D_i\sim N(0,v)$ at one known $v>0$. Denote its spectral law by $\mu_{A,v}$ and set
\begin{equation}\label{eq:four-statistics}
T_j=\tr H^j,\qquad
\calL_{A,v}=\Law(T_1,T_2,T_3,\det H).
\end{equation}
These four statistics come from one spectrum and their \emph{joint} law is retained. The proofs below do not assert finite inverse fibers for this four-dimensional statistic map; they use cumulants and stationary phase instead of the branch-chart argument in Section~\ref{sec:proof}. Equal $\mu$-laws imply equal $\calL$-laws; the reverse implication is neither needed nor asserted.

\subsection{One variance contains every variance}\label{subsec:variance}
The value $q_A=\E_vT_2-nv$ is determined by the law. For $u>0$, Gaussian density reweighting descends to the observed spectrum:
\begin{equation}\label{eq:variance-reweight}
\frac{d\mu_{A,u}}{d\mu_{A,v}}(\lambda)
=\left(\frac vu\right)^{n/2}
\exp\!\left[-\frac12(u^{-1}-v^{-1})(s_2(\lambda)-q_A)\right].
\end{equation}
Indeed, the density ratio on the latent space is a function only of $\norm{D}^2=s_2(\lambda)-q_A$. The same reasoning applies to the four-statistic law, since it contains $T_2$. Equality at one known variance therefore implies equality at every positive variance. This exact information identity supplies no uniform control on reweighting from a finite dataset.

The mean characteristic polynomial alone is much weaker:
\begin{equation}\label{eq:mean-chi}
\E_v\chi_{H_A(D)}(z)=\chi_A(z).
\end{equation}
In the diagonal expansion, every nonempty selected subset has zero expectation. Ordinary cospectrality thus survives this particular averaging.

\subsection{Distinct strengths provide internal labels}
Define the squared row strengths
\begin{equation}\label{eq:strengths}
r_i=(A^2)_{ii}=\sum_j a_{ij}^2.
\end{equation}
The cubic trace is separable:
\begin{equation}\label{eq:cubic}
T_3=c+\sum_i(D_i^3+3r_iD_i),\qquad c=\tr A^3=\E T_3.
\end{equation}
The reconstruction has four steps: Gaussian reweighting supplies variance-dependent cumulants; their coefficients recover the strength multiset; distinct strengths label stationary frequencies; determinant-weighted amplitudes give a rectangular grid of determinant values. Multiaffine interpolation then recovers labelled principal minors. Appendix~\ref{app:generic} proves each step.

\begin{theorem}[Snapshot rigidity with distinct strengths]\label{thm:generic}
Let $A,B$ be real symmetric zero-diagonal matrices of the same order, and fix known $v>0$. If the $r_i(A)$ are pairwise distinct, then
\[
\calL_{A,v}=\calL_{B,v}\quad\Longleftrightarrow\quad A\sim B.
\]
For $n\ge3$, the distinct-strength locus is open, dense, and of full Lebesgue measure in the space of real off-diagonal weights.
\end{theorem}

Appendix~\ref{app:generic} proves the theorem, including the all-order cumulant coefficient and the noncompact stationary-phase justification. Briefly, choose $s>\max_i r_i$ and put $a_i=\sqrt{s-r_i}$. The observable phase
\[
T_3-c-3sT_1=\sum_i(d_i^3-3a_i^2d_i)
\]
has stationary points $d_i=\epsilon_i a_i$. For an admissible $s$, their phase values are distinct. Leading oscillatory amplitudes recover $\det(A+\diag(\epsilon_i a_i))$ at all corners; multiaffine interpolation then gives corresponding principal minors. No latent realization or physical change of the perturbation law is observed.

For a simple graph, $r_i$ is its degree. A graph with $n\ge2$ cannot have $n$ distinct degrees, because that would require both an isolated vertex and a universal vertex. Theorem~\ref{thm:generic} therefore excludes every nontrivial simple graph, despite its genericity for real weights.

\subsection{Equal strengths and deletion-profile labels}
Let
\[
p_i(z)=\det(zI-A_{\widehat{\{i\}}}),\qquad
L_S(z)=\sum_{i\in S}p_i(z).
\]
These are vertex-deletion profiles and their subset sums. Equal strengths make the stationary frequencies depend only on subset cardinality. The proof therefore first recovers unlabelled families of whole determinant polynomials, then labels them using the $L_S$. This differs from the frequency labels of Theorem~\ref{thm:generic}.

\begin{theorem}[Snapshot rigidity with separating profiles]\label{thm:equal}
Let $A,B$ have the same order, and suppose $A$ has constant squared row strength.
\begin{enumerate}
\item If $L_S\ne L_T$ for all distinct subsets $S,T\subseteq[n]$, equality $\calL_{A,v}=\calL_{B,v}$ implies $A\sim B$ for any real symmetric zero-diagonal $B$.
\item If $A,B$ are nonnegative, it suffices that the $p_i$ are pairwise distinct and that $p_i+p_j$ are distinct across unordered pairs. Then equality of the four-statistic laws implies $B=PAP^{\mathsf T}$.
\end{enumerate}
The corresponding converses hold. The common positive Gaussian variance is known.
\end{theorem}

The comparator need not be assumed to have constant strength: this follows from the law. Appendix~\ref{app:equal} proves that translated cubic phases recover, for each cardinality $k$, the unlabelled polynomial family
\begin{equation}\label{eq:binary-pencils}
\bigl\{Q_S(z,t)=\det(zI-A-tP_S):|S|=k\bigr\},
\end{equation}
where $P_S=\diag(\one_S)$. Unique factorization makes the family coherent across $(z,t)$, and the coefficient $[t]Q_S=-L_S$ labels its members when the stated sums separate. This is a mathematical extraction from a single fixed input law, not an experiment with observed binary masks.

\subsection{An exact control beyond the one-vertex spectral deck}
Consider the retained pair of $12$-vertex, $4$-regular simple graphs defined by the switching blocks in Figure~\ref{fig:graph-control} and Appendix~\ref{app:graph-data}. The construction is standard Godsil--McKay switching~\cite{abiad2015}. Their ordinary characteristic polynomials and every corresponding one-vertex deletion polynomial agree. The twelve common deletion profiles are distinct, so an isomorphism would have to fix every vertex; one differing edge then certifies nonisomorphism. This belongs to the established setting of hyper-cospectral graphs~\cite{lv2026}, and no claim is made that the pair or its size is new.

\begin{figure*}[t]
\centering\includegraphics[width=0.84\textwidth]{figures/graph_control.pdf}
\caption{The exact switching blocks of the regular-graph control. Filled cells are edges between vertices $1$--$4$ and $5$--$12$. The two graphs share the zero block on the first four vertices and the cycle $5$--$6$--$\cdots$--$12$--$5$ on the last eight; the cross block is complemented. Appendix~\ref{app:graph-data} specifies the matrices and deletion profiles. Ordinary and corresponding one-vertex-deleted spectra agree, while the determinant-square totals in~\eqref{eq:gm-certificate} differ by $832$.}\label{fig:graph-control}
\end{figure*}

All $66$ pair sums and all $4096$ subset sums of the profiles separate in the supplied exact calculation. Moreover,
\begin{equation}\label{eq:gm-certificate}
\begin{aligned}
\sum_{|S|=2}\det(A+P_S)^2&=561968,\\
\sum_{|S|=2}\det(B+P_S)^2&=561136.
\end{aligned}
\end{equation}
For the same mask $D$, the first three statistics agree pointwise:
\[
T_1=\sum_iD_i,\qquad T_2=48+\sum_iD_i^2,
\]
\[
T_3=36+\sum_i(D_i^3+12D_i).
\]
The determinant's joint relation to these statistics supplies the distinction. The difference in~\eqref{eq:gm-certificate} is $832$. The extraction argument for \eqref{eq:binary-pencils} makes this an exact distinction between the snapshot laws; Appendix~\ref{app:equal} also gives its explicit oscillatory certificate. It is not a finite-sample detection guarantee. Conversely, walk-regular and vertex-transitive graphs have repeated singleton profiles and fail these sufficient labelling tests. Failure of the tests leaves their snapshot identifiability undecided.

\section{Scope, limitations, and verification}\label{sec:verification}
\subsection{What the results leave unresolved}
The universal theorem uses complete spectra, exact scalar readings, full input support, and exact reuse of masks in a fixed physical basis. The zero diagonal supplies the norm and distance identities, and real symmetry determines the final sign gauge. Unknown diagonals, restricted input support, imperfect mask reuse, and noisy measurements require separate analysis.

Support is an ideal information object: arbitrarily low-probability regions can matter, and equality does not come with an estimator for its slices. The snapshot proofs use variance reweighting, high cumulants, high-frequency limits, and potentially exponentially many polynomial data. Four statistics per snapshot therefore do not constitute a finite-sample or computational-efficiency claim.

Quantitative recovery has two distinct interfaces: anonymous observations must first yield aligned principal-minor data, after which the matrix can be reconstructed. Approximate recovery from already labelled minors is treated by Brunel and Urschel under explicit separation assumptions~\cite[Section 5.3]{brunel2024}. That result supplies no bounds on our preceding branch, matching, or continuation steps. A stable version of the present theorem would have to control those steps as well.

The principal unresolved question for this work is whether $\mu_{A,v}=\mu_{B,v}$ always implies $A\sim B$ without the scalar or a separating hypothesis. A snapshot density pools inverse-branch contributions; the augmented support exposes distance sets. Our results do not bridge this distinction on all repeated-strength or repeated-profile loci. Failure of a sufficient labelling test is not a counterexample to identification.

\subsection{Hand proofs and formal coverage}
All stated theorems have hand proofs here. Two supplied Lean~4 modules using mathlib~\cite{lean4,mathlib} also verify the analytic matching component of Lemma~\ref{lem:matching}: pointwise coverage yields one fixed match, and distinct branch values make it a same-branch identity. Coherent matching is a conclusion, not a premise.

The formal inputs are a connected open domain, analytic branches, a finite $B$-branch family with distinct fiber values, and coverage of cross-fiber distance sets. Constructing these inputs from spectra, deriving the affine map, aligning polynomials and recovering the matrix remain hand arguments. The snapshot and conditional moment results are also outside the formal scope.

The companion contains unchanged formal sources, successful supplied cold-compilation receipts, and a scope note identifying nine audited declarations; Lean was not rerun for this revision. Fresh replays passed the retained cumulant/interpolation checks, all $29$ equal-strength checks, and all $26$ correlated-protocol checks. These support the formulas and examples, whose exact definitions are in Appendix~\ref{app:examples}; they do not replace the general arguments.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst-driven workflow, set research objectives and controls, and supervised criticism, repair, formalization, and manuscript preparation. Narrative catalysts helped generate questions; they supplied no mathematical evidence. This candidate does not test or establish the effectiveness of that prompting method.

OpenAI models contributed substantively to hypothesis generation, derivations, proof drafts, computational code, literature comparison, criticism, formalization, and writing. Their role was not limited to stylistic editing. The internal reviews and scoped Lean acceptance are development controls, not external human peer review. 

\section*{Acknowledgments and availability}
The author thanks the cited researchers and Lean/mathlib contributors. Citation implies neither participation nor endorsement. EQP AI supported this work.

The companion preserves editable sources and figures, data and diagnostic code, formal evidence, scoped replay outputs, claim and source/version maps, deferred findings, and saved comparison manuscripts.

\clearpage\onecolumn
\appendix
\numberwithin{equation}{section}
\input{appendices_single_snapshot.tex}
\input{appendix_conditional.tex}
\input{appendix_compression.tex}

\input{appendix_examples.tex}

\clearpage
\begingroup\small\raggedright
\input{references.tex}

\endgroup

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}

%% file: appendices_single_snapshot.tex
\section{Distinct-strength snapshot rigidity}\label{app:generic}
\label{app:single-snapshot}

Throughout this appendix, $H=A+\operatorname{diag}D$, where $A$ is real
symmetric with zero diagonal and $D_i$ are independent $N(0,v)$ variables,
$v>0$. Write $T_j=\operatorname{tr}H^j$, $Z=\det H$,
$q=\operatorname{tr}A^2$, $c=\operatorname{tr}A^3$, and
$r_i=(A^2)_{ii}$. Every expectation below is a functional of the exact
\emph{joint} law of $(T_1,T_2,T_3,Z)$. The oscillatory limits are
identifiability arguments, with no finite-sample guarantee.

\subsection{Recovering the squared row strengths}
\label{app:strengths}
Trace expansion gives
\begin{equation}\label{eq:app-traces}
\begin{aligned}
T_2&=q+\sum_iD_i^2,\\
T_3&=c+\sum_i(D_i^3+3r_iD_i).
\end{aligned}
\end{equation}
In particular $q=\mathbb E_vT_2-nv$ and $c=\mathbb E_vT_3$.
The Gaussian change of measure to any variance $w>0$ is observable:
\begin{equation}\label{eq:app-reweight}
\mathbb E_w F
=\mathbb E_v\!\left[
 F\left(\frac vw\right)^{n/2}
 \exp\!\left\{-\frac{w^{-1}-v^{-1}}2(T_2-q)\right\}\right]
\end{equation}
whenever the expectation exists. This follows because the latent density
ratio depends on $D$ only through its observed squared norm.

Let $\kappa_{2m}(v)$ denote the order-$2m$ cumulant of $T_3-c$.
Cumulants are defined from finite moments; a moment-generating function for
the cubic statistic is not needed. For every $m\ge1$,
\begin{equation}\label{eq:app-cumulants}
\begin{aligned}
\relax[v^{2m-1}]\kappa_{2m}(v)&=C_m\sum_i r_i^{m+1},\\
C_m&=\binom{2m}{m-1}(2m-2)!\,3^{2m},
\end{aligned}
\end{equation}
and all lower coefficients in $v$ vanish.

Here is the combinatorial argument. Cumulants add over independent sites,
so consider $D^3+3rD$ at one site. In a cumulant of $2m$ copies, choose
$l$ cubic arguments and $2m-l$ linear arguments. Wick pairings contain
$m+l$ pair edges. The connected-diagram form of the moment--cumulant formula~\cite{peccati2008} cancels precisely
the pairings disconnected on the argument blocks. A connected graph on
$2m$ blocks has at least $2m-1$ edges, hence $l\ge m-1$. Equality gives
a tree with $m-1$ trivalent vertices and $m+1$ leaves. For the specified
vertex degrees, the Pr\"ufer count is
$(2m-2)!/(2!)^{m-1}$. There are $\binom{2m}{m-1}$ choices of the
trivalent blocks, $(3!)^{m-1}$ assignments of their distinguishable Gaussian
factors, and a factor $(3r)^{m+1}$ from the leaves. Multiplication proves
\eqref{eq:app-cumulants}; summing sites completes the argument.

Equation~\eqref{eq:app-reweight} determines the finite polynomial
$\kappa_{2m}(v)$ from one exact observed law. Together with
$\sum_i r_i=q$, equation~\eqref{eq:app-cumulants} for
$m=1,\ldots,n-1$ supplies the first $n$ power sums of the strengths.
Newton identities recover $\prod_i(u-r_i)$, including repeated roots.
Consequently equal four-statistic laws give equal strength multisets.

\subsection{Distinct strengths and separated stationary phases}
\label{app:generic-snapshot}
Suppose the $r_i$ are pairwise distinct. After one permutation of the
comparator $B$, its strengths agree with those of $A$ coordinatewise.
Choose $s>\max_i r_i$ and put $a_i=\sqrt{s-r_i}$. The phase
\begin{equation}\label{eq:app-generic-phase}
\Phi_s=T_3-c-3sT_1
=\sum_i(d_i^3-3a_i^2d_i)
\end{equation}
is observed. Its stationary points are $d_i^\epsilon=\epsilon_i a_i$,
$\epsilon\in\{-1,1\}^n$, with
\begin{equation}\label{eq:app-generic-frequencies}
\begin{aligned}
\omega_\epsilon&=-2\sum_i\epsilon_i a_i^3,\\
\Phi_s''(d^\epsilon)&=\operatorname{diag}(6\epsilon_i a_i).
\end{aligned}
\end{equation}
One may choose $s$ so that all $\omega_\epsilon$ are distinct. Indeed,
a nontrivial coincidence would give a nonzero linear combination of
$(s-r_i)^{3/2}$ vanishing. Their expansions at infinity show that an
identically vanishing combination would satisfy
$\sum_i b_i r_i^k=0$ for $k=0,\ldots,n-1$. The Vandermonde matrix is
invertible, so all $b_i$ would vanish. Each of the finitely many potential
coincidences is therefore a nonzero analytic function. Its first nonzero
term at infinity also shows that every sufficiently large $s$ avoids it.
This is existence of separated frequencies, not a quantitative gap bound.

\subsection{Recovering corner values and interpolating minors}
Set $f_A(d)=\det(A+\operatorname{diag}d)$ and let $\rho_v$ be the
$N(0,vI)$ density. The transform
\begin{equation}\label{eq:app-generic-transform}
K_A(t;s)=\mathbb E_v[Z e^{it\Phi_s}],\qquad t>0,
\end{equation}
is determined by the four-statistic law. Local stationary phase~\cite[Theorem 3.15]{evanszworski} gives
\begin{equation}\label{eq:app-generic-asymptotic}
\begin{aligned}
t^{n/2}K_A(t;s)
={}&B_s\sum_\epsilon
 e^{it\omega_\epsilon+i\pi\sum_i\epsilon_i/4}
 f_A(d^\epsilon)+o(1),\\
B_s={}&\frac{(2\pi)^{n/2}\rho_v(a)}
 {\sqrt{6^n\prod_i a_i}}>0.
\end{aligned}
\end{equation}
To justify the noncompact domain, localize near the finitely many nondegenerate critical points. The amplitude $f_A\rho_v$ is Schwartz. On the complement of those neighborhoods, use
\[
\mathcal{L}_t=\frac{\nabla\Phi_s\cdot\nabla}{it\,|\nabla\Phi_s|^2},
\qquad \mathcal{L}_t e^{it\Phi_s}=e^{it\Phi_s}.
\]
The gradient is bounded away from zero on the remaining compact region and satisfies $|\nabla\Phi_s(d)|\ge c_s|d|^2$ outside a sufficiently large ball. All derivatives of the coefficients of $\mathcal{L}_t$ have at most polynomial growth there. Repeated integration by parts applies its formal adjoint to the Schwartz amplitude and gives $O(t^{-N})$ for every fixed $N$. The compactly supported local stationary-phase theorem therefore accounts for the full leading term in~\eqref{eq:app-generic-asymptotic}.

Subtract the expansions for $A$ and $B$. Since their transforms agree,
the resulting exponential sum tends to zero. Multiply it by
$e^{-it\omega_\eta}$ and average over $t\in[T,2T]$. Every unequal-frequency
term has average bounded by $2/(T|\omega_\epsilon-\omega_\eta|)$, while
the $o(1)$ term also averages to zero. It follows that
$f_A(d^\eta)=f_B(d^\eta)$ for every $\eta$.

A multiaffine polynomial is determined by these rectangular-cube values.
Explicitly, its coefficient on $\prod_{i\in S}d_i$ is
\begin{equation}\label{eq:app-walsh}
\frac{1}{2^n\prod_{i\in S}a_i}
\sum_\epsilon f_A(d^\epsilon)\prod_{i\in S}\epsilon_i.
\end{equation}
On the other hand, determinant multilinearity gives
\begin{equation}\label{eq:app-minor-expansion}
f_A(d)=\sum_{S\subseteq[n]}\det A[S]\prod_{i\notin S}d_i.
\end{equation}
Thus every corresponding principal minor of $A$ and the relabelled $B$
agrees. The symmetric principal-minor equivalence theorem gives diagonal
sign conjugacy~\cite{engel1980,rising2015}. Undoing the permutation proves the
distinct-strength snapshot criterion.

For $n\ge3$, every difference
$r_i-r_j=\sum_{k\ne i,j}(a_{ik}^2-a_{jk}^2)$ is a nonzero polynomial
in the independent edge weights. Their product is nonzero, so the locus
of pairwise distinct strengths is open dense and has full Lebesgue
measure. For an ordinary simple graph the strengths are degrees. If all
$n\ge2$ degrees were distinct they would be $0,1,\ldots,n-1$, requiring
both an isolated vertex and a universal vertex. Hence the criterion does
not apply to any such graph.

\section{Equal-strength snapshot rigidity}\label{app:equal}
\label{app:equal-strength}
Retain the Gaussian model and the notation $T_j,Z,q,c,r_i$ of
Appendix~\ref{app:generic}, including
$f_A(d)=\det(A+\operatorname{diag}d)$.
Assume $r_i(A)=r$ for all $i$. The comparator need not be assumed to have
constant strength. Direct Gaussian moments give
\begin{equation}\label{eq:app-cubic-variance}
\operatorname{Var}(T_3)
=15nv^3+18v^2q+9v\sum_i r_i^2.
\end{equation}
Equal observed laws imply equal $q$ and $\sum_i r_i^2=q^2/n$.
Therefore $\sum_i(r_i(B)-q/n)^2=0$, and $B$ has the same constant
strength. If $q=0$, real symmetry forces both matrices to vanish.

\subsection{Recovering polynomial families by cardinality}
Fix $m\in\mathbb R$ and $a>0$, and write $s=r+a^2$. Define
\begin{equation}\label{eq:app-translated-phase}
\begin{aligned}
\Phi_{m,a}
={}&T_3-3mT_2+(3m^2-3s)T_1\\
 &-nm^3+3snm-c\\
={}&\sum_i[(d_i-m)^3-3a^2(d_i-m)].
\end{aligned}
\end{equation}
The parameter $m$ changes the statistic computed from a snapshot, not the
experimental mean. The critical points are $m\mathbf1+a\epsilon$.
When $k$ coordinates have positive sign, their frequency and signature
are
\begin{equation}\label{eq:app-class-data}
\omega_k=-2a^3(2k-n),\qquad \operatorname{sgn}\Phi''=2k-n,
\end{equation}
and $|\det\Phi''|=(6a)^n$. Their common Gaussian density is
\begin{equation}\label{eq:app-class-density}
\rho_k=(2\pi v)^{-n/2}
\exp\!\left[-\frac{n(m^2+a^2)+2ma(2k-n)}{2v}\right].
\end{equation}

For $j\ge0$, let $K_{A,j}(T;m,a)=\mathbb E_v[Z^j e^{iT\Phi_{m,a}}]$.
The same localization argument as above yields
\begin{equation}\label{eq:app-class-asymptotic}
\begin{aligned}
T^{n/2}K_{A,j}
={}&\frac{(2\pi)^{n/2}}{(6a)^{n/2}}
\sum_{k=0}^{n}e^{iT\omega_k+i\pi(2k-n)/4}\rho_k\\
&\quad\cdot\sum_{|S|=k}
 f_A\bigl((m-a)\mathbf1+2a\mathbf1_S\bigr)^j+o(1).
\end{aligned}
\end{equation}
The frequencies separate cardinalities, not individual subsets.
Ces\`aro demodulation and division by the known nonzero prefactors recover
the power sums of the $\binom nk$ determinant values in each class.
Powers $j=1,\ldots,\binom nk$ determine that finite multiset by Newton
identities. This use of moments is finite-atomic and does not require a
general moment-determinacy assertion for Gaussian polynomials.

Put $t=2a>0$ and $z=a-m$. The corner determinants are $(-1)^nQ_S(z,t)$,
where
\begin{equation}\label{eq:app-pencils}
Q_S(z,t)=\det(zI-A-tP_S),\qquad P_S=\operatorname{diag}\mathbf1_S.
\end{equation}
Consequently the law supplies the scalar multiset
$\{Q_S(z,t):|S|=k\}$ at every real $z$ and positive $t$.
To establish coherence across these parameters, form
\begin{equation}\label{eq:app-product-polynomial}
R_{A,k}(u,z,t)=\prod_{|S|=k}(u-Q_S(z,t)).
\end{equation}
Equality of the observed laws gives equality of these polynomials on the
open parameter set $\mathbb R\times(0,\infty)$, hence everywhere.
Unique factorization in $\mathbb R[z,t,u]$, with factors monic and linear
in $u$, gives the multiset of complete polynomials $Q_S$, including
multiplicities. Crossings of numerical values do not supply an extra
labelling ambiguity at this polynomial level. No cross-trial pairing has
been assumed.

\subsection{Deletion profiles supply labels under the stated criteria}
\label{app:profile-labels}
Let $p_i(z)=\chi_{A_{\widehat i}}(z)$. Diagonal multilinearity gives
\begin{equation}\label{eq:app-pencil-expansion}
Q_S(z,t)=\sum_{T\subseteq S}(-t)^{|T|}\chi_{A_{\widehat T}}(z).
\end{equation}
The empty family supplies $\chi_A$, and the singleton family supplies
$\{p_i\}$ because $Q_{\{i\}}=\chi_A-tp_i$. If every subset sum
$L_S=\sum_{i\in S}p_i$ is distinct, then the singleton profiles can first
be ordered to fix vertex labels. The coefficient $[t]Q_S=-L_S$ labels
each remaining pencil, and its highest coefficient is
\begin{equation}\label{eq:app-deletion-recovery}
[t^{|S|}]Q_S=(-1)^{|S|}\chi_{A_{\widehat S}}.
\end{equation}
Thus all corresponding principal minors agree, proving the signed
criterion by the same established principal-minor theorem. Different
subset cardinalities already have different leading coefficients in
$L_S$, since each $p_i$ is monic of degree $n-1$.

For nonnegative matrices, distinct singleton profiles and distinct
unordered pair sums suffice. One may use the two-site pencils: for
$n\ge4$, their recovered deletion polynomials give
\begin{equation}\label{eq:app-edge-magnitude}
a_{ij}^2=-[z^{n-4}]\chi_{A_{\widehat{\{i,j\}}}}(z)
-\frac q2+r_i+r_j.
\end{equation}
The coefficient is minus the total squared edge weight remaining after
removing vertices $i,j$. Alternatively, the complementary $(n-2)$-site
family is labelled by
$\sum_\ell p_\ell-(p_i+p_j)$; its highest coefficient is
$(-1)^{n-2}(z^2-a_{ij}^2)$. For $n=2$, the complementary family consists only of $S=\varnothing$ and directly gives $z^2-a_{12}^2$; $n=1$ is trivial. For $n=3$, the same complementary-pair argument applies whenever the stated labels separate. Since entries are nonnegative, their squares
fix the matrix. For signed matrices, these pair magnitudes alone do not
fix the cycle signs; the all-subset criterion retains that information.

\subsection{Constants in the regular-graph separation certificate}
\label{app:regular-certificate}
For the pair in Appendix~\ref{app:graph-data}, $q=48$, $c=36$,
and $r=4$. Choose $m=a=1/2$, hence $s=17/4$. The phase is
\begin{equation}\label{eq:app-witness-phase}
\Phi=T_3-\frac32T_2-12T_1+39.
\end{equation}
At $k=2$, equation~\eqref{eq:app-class-data} gives frequency $2$,
signature $-8$, and $\sqrt{|\det\Phi''|}=3^6=729$.
The critical diagonal has two entries equal to one and ten equal to
zero, so its Gaussian density is $(2\pi v)^{-6}e^{-1/v}$.
Writing $K_M(T)=\mathbb E_M[Z^2e^{iT\Phi}]$, the exact determinant-square
sum difference $561968-561136=832$ therefore yields
\begin{equation}\label{eq:app-witness-limit}
\begin{aligned}
\lim_{R\to\infty}\frac1R\int_R^{2R}
&e^{-2iT}T^6\bigl(K_A(T)-K_B(T)\bigr)\,dT\\
&=\frac{832}{729v^6}e^{-1/v}\ne0.
\end{aligned}
\end{equation}
This is an exact-law separation. The need for high-frequency asymptotics
and small Gaussian weights prevents treating it as a finite-data
performance claim.

%% file: appendix_conditional.tex
\section{A finite conditional-moment consequence}\label{app:conditional}
This appendix records a sufficient representation of the Gaussian correlated data using finitely many \emph{orders} of conditional moments. Its data remain measures over a continuum of spectral pairs. It is not a reconstruction theorem from finitely many scalar moments, observations, or trials.

The classical additive inverse eigenvalue map has at most $n!$ distinct complex inverse points, and therefore at most $n!$ real inverse points~\cite{alexander1978,cobb2026}. The main support theorem only requires local finiteness, so this quantitative bound is an additional classical input used solely here. Put $M=(n!)^2$, use independent $X,Y\sim N(0,vI_n)$, and define
\[
Z_A=(c_A(X),c_A(Y)),\qquad \Delta_A=2(R_A-q_A).
\]
For every Borel $E\subseteq\R^{2n}$ and integer $k\ge1$, let
\begin{equation}\label{eq:conditional-measures}
\nu_{A,k}(E)=\E\bigl[\one_{\{Z_A\in E\}}\Delta_A^k\bigr].
\end{equation}
These finite measures include dependence on the entire event $E$, not only the unconditional values $\E\Delta_A^k$.

\begin{proposition}\label{prop:conditional}
Fix $n$ and known $v>0$. If $A$ and $B$ have the same single-snapshot spectral law and the same measures $\nu_{A,k}=\nu_{B,k}$ for $k=1,\ldots,2M-1$, then $A\sim B$.
\end{proposition}

\begin{proof}
The common spectral marginal determines $q_A=q_B$ and, by independence, the common order-zero pair measure $\nu_0=\Law Z_A=\Law Z_B$.

The exceptional outputs have zero probability under the Gaussian pushforward. To see this explicitly, $\det Dc_A$ is a nonzero polynomial, so its zero set has zero input measure. Its critical values have zero Lebesgue measure by Sard's theorem. On the regular input set, a countable collection of inverse-function charts shows that the preimage of that null output set is again null. The same holds for $B$.

At a pair of common regular outputs, conditioning restricts each latent vector to a fiber of at most $n!$ points. The conditional law of $\Delta_A$ therefore has at most $M$ atoms. All real branches have positive weights: the Gaussian density is positive and the regular Jacobian determinants are nonzero. The corresponding facts hold for $B$.

The Radon--Nikodym derivative $d\nu_{A,k}/d\nu_0$ is the conditional $k$th moment of $\Delta_A$. Equality of the measures gives equality of these conditional moments almost everywhere, simultaneously for the finitely many orders $0,\ldots,2M-1$. The difference of two probability measures with at most $M$ atoms has at most $2M$ distinct support points. If they are $t_1,\ldots,t_h$, the first $h$ zero-moment equations are a Vandermonde system in their signed masses, and force every mass to vanish. Hence the conditional laws agree almost everywhere. Integrating them against $\nu_0$ gives equality of the joint laws of $(Z_A,\Delta_A)$, and therefore of the original protocol laws. Corollary~\ref{cor:gaussian} proves $A\sim B$.
\end{proof}

Neither the factorial bound nor the moment order is claimed to be sharp. This argument is a finite-atomic uniqueness consequence of classical fiber bounds and the main theorem. It does not reduce the observation channel to $2M$ ordinary numerical summaries.

%% file: appendix_compression.tex
\section{Two compressed summaries of the correlated data}\label{app:compression}
Use independent $X,Y\sim N(0,vI_n)$ and the observable distance $\Delta=\|X-Y\|^2$. The following identities are controls on particular summaries. Neither establishes that the full correlated datum is necessary, or that a complete single-snapshot law can fail to identify the matrix.

\subsection{A conditional mean can be redundant}
Suppose a permutation automorphism group of $A$ acts transitively on the coordinates. Write $s_k(\lambda)=\sum_\alpha\lambda_\alpha^k$ for an observed spectrum. Conditional symmetry and $\sum_iX_i=s_1(\lambda)$ imply
\[
\E[X\mid\lambda]=\frac{s_1(\lambda)}n\one,
\qquad \norm{X}^2=s_2(\lambda)-q_A.
\]
Conditioning the independent shots separately gives
\begin{equation}\label{eq:conditional-mean}
\begin{aligned}
\E[\Delta\mid\lambda,\mu]
={}&s_2(\lambda)+s_2(\mu)-2q_A\\
&-\frac2n s_1(\lambda)s_1(\mu).
\end{aligned}
\end{equation}
The conditional first moment therefore adds no information to the original marginal law on this class. The proof of Theorem~\ref{thm:main} uses the entire finite distance set over each regular pair, not this average.

\subsection{A tilted two-determinant statistic reduces to a replica moment}
Let $\chi_A(z)=\det(zI-A)$. Diagonal multilinearity gives the snapshot second-replica polynomial
\begin{equation}\label{eq:replica}
\begin{aligned}
M_{2,A}(z,w;u)
&=\E_{D\sim N(0,uI_n)}[\chi_{H_A(D)}(z)\chi_{H_A(D)}(w)]\\
&=\sum_{S\subseteq[n]}u^{|S|}\chi_{A_{\widehat S}}(z)\chi_{A_{\widehat S}}(w).
\end{aligned}
\end{equation}
For independent variance-$v$ masks, a Gaussian change of measure gives, for $t\ge0$,
\begin{equation}\label{eq:tilt}
\begin{aligned}
&\E[\chi_{H_A(X)}(z)\chi_{H_A(Y)}(w)e^{-t\Delta}]\\
&\quad=(1+4vt)^{-n/2}M_{2,A}(z,w;\beta(t)),\\
&\hspace{4em}\beta(t)=\frac{2v^2t}{1+4vt}.
\end{aligned}
\end{equation}
Under the normalized tilt, different sites remain independent; each pair $(X_i,Y_i)$ has zero mean and cross-covariance $\beta(t)$. In the determinant expansions, only terms selecting the same subset in both factors survive. This proves \eqref{eq:tilt}. The case $t=0$ uses the polynomial's continuous value at $u=0$.

Section~\ref{subsec:variance} shows that one exact snapshot law at a known Gaussian variance determines every positive-variance version of \eqref{eq:replica}. Thus the entire family \eqref{eq:tilt} contains no additional ideal identifying information. The proof of Theorem~\ref{thm:main} uses the full joint support, rather than only the expectations in~\eqref{eq:tilt}. These identities do not decide whether this compressed family is itself a complete invariant. On forests, the equal-argument replica polynomial also has the established matching-polynomial/GBS connection~\cite{bradlerduality2019}; we do not treat that invariant as a separate contribution.

%% file: appendix_examples.tex
\clearpage
\section{Exact examples}\label{app:examples}
\subsection{A regular graph pair with equal vertex-deletion profiles}\label{app:graph-data}
Let $C_8$ be the adjacency matrix of the cycle on vertices $5,6,\ldots,12$ in that cyclic order, and let $J$ be the $4\times8$ all-ones matrix. The pair used in Section~\ref{sec:snapshot} is
\begin{equation}\label{eq:graph-blocks}
A=\begin{pmatrix}0_4&N\\N^{\mathsf T}&C_8\end{pmatrix},
\qquad
B=\begin{pmatrix}0_4&J-N\\(J-N)^{\mathsf T}&C_8\end{pmatrix},
\qquad
N=\begin{pmatrix}
1&1&0&0&1&0&0&1\\
0&1&1&1&0&1&0&0\\
1&0&0&1&0&1&1&0\\
0&0&1&0&1&0&1&1
\end{pmatrix}.
\end{equation}
Every row of $N$ has four ones and every column has two, so both graphs are $4$-regular. Their common characteristic polynomial is
\begin{equation}\label{eq:graph-charpoly}
\begin{aligned}
\chi(z)={}&z^{12}-24z^{10}-12z^9+186z^8+124z^7-612z^6\\
&-416z^5+869z^4+492z^3-476z^2-160z+64.
\end{aligned}
\end{equation}
The corresponding deletion profiles agree and have the form
\[
p_i(z)=z^{11}-20z^9+\sum_{j=0}^{8}b_{ij}z^j.
\]
Their exact coefficient vectors are given below; zero coefficients of $z^{10}$ and the common leading coefficients have been omitted.
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$i$ & $b_{i8}$ & $b_{i7}$ & $b_{i6}$ & $b_{i5}$ & $b_{i4}$ & $b_{i3}$ & $b_{i2}$ & $b_{i1}$ & $b_{i0}$ \\
\midrule
1 & -8 & 122 & 58 & -292 & -118 & 261 & 68 & -44 & 0 \\
2 & -8 & 124 & 56 & -322 & -118 & 361 & 76 & -140 & 0 \\
3 & -10 & 124 & 90 & -294 & -240 & 243 & 180 & -68 & -32 \\
4 & -10 & 124 & 88 & -288 & -220 & 209 & 116 & -44 & 0 \\
5 & -8 & 122 & 58 & -294 & -110 & 271 & 34 & -68 & 0 \\
6 & -8 & 122 & 58 & -296 & -110 & 299 & 58 & -100 & 0 \\
7 & -8 & 122 & 58 & -290 & -122 & 245 & 70 & -52 & 0 \\
8 & -10 & 128 & 84 & -346 & -232 & 395 & 234 & -148 & -64 \\
9 & -12 & 128 & 118 & -314 & -360 & 231 & 334 & 20 & -32 \\
10 & -10 & 126 & 86 & -318 & -228 & 317 & 214 & -100 & -64 \\
11 & -8 & 122 & 58 & -294 & -112 & 273 & 54 & -52 & 0 \\
12 & -8 & 124 & 56 & -324 & -110 & 371 & 38 & -156 & 32 \\
\bottomrule
\end{tabular}
\end{center}
The rows are distinct. Any graph isomorphism would preserve the deletion profile, hence fix each vertex; however, $A_{1,5}=1$ and $B_{1,5}=0$. This proves nonisomorphism independently of the switching construction. Exact enumeration of sums of these integer vectors gives $66$ distinct pair sums and $4096$ distinct subset sums. Thus this pair satisfies both separation tests of Theorem~\ref{thm:equal}.

The retained exact determinant calculation gives
\[
\sum_{|S|=2}\det(A+P_S)^2=561968,
\qquad
\sum_{|S|=2}\det(B+P_S)^2=561136.
\]
Appendix~\ref{app:equal} converts their difference into the nonzero oscillatory certificate~\eqref{eq:app-witness-limit}. The companion's integer edge lists, deletion-polynomial table, and unchanged checking script reproduce these values. No graph search, minimality claim, or finite-sample detection result is needed for this example.

\clearpage
\subsection{Six inverse points over one spectrum}\label{app:fiber-visual}
For the matrix and mask in~\eqref{eq:fiber-example}, the target characteristic polynomial is
\[
z^3-40z^2+286z+58.
\]
Writing an inverse mask as $(x,y,40-x-y)$, the retained exact elimination gives
\begin{equation}\label{eq:fiber-eliminant}
\begin{aligned}
0={}&x^6-80x^5+2187x^4-23540x^3+88549x^2-17790x,\\
y={}&\frac{x^3-40x^2+292x+30}{3}.
\end{aligned}
\end{equation}
There are six simple real roots, and all six corresponding points are regular for $c_A$. The companion contains the rational isolating intervals, the exact elimination identities, and the polynomial gcd check excluding a zero Jacobian on this fiber. The following coordinates are rounded for display only.
\begin{center}
\begin{minipage}[c]{0.43\textwidth}
\centering\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Point & $d_1$ & $d_2$ & $d_3$ \\
\midrule
1 & 0.000000 & 10.000000 & 30.000000 \\
2 & 0.212697 & 30.102471 & 9.684832 \\
3 & 9.298411 & 30.220996 & 0.480594 \\
4 & 9.754255 & 0.165400 & 30.080345 \\
5 & 30.348463 & 0.801174 & 8.850364 \\
6 & 30.386175 & 8.709959 & 0.903866 \\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{0.55\textwidth}
\centering
\includegraphics[width=\linewidth]{figures/inverse_fiber.pdf}
\end{minipage}
\captionsetup{hypcap=false}
\captionof{figure}{A single inverse fiber for the fixed matrix in~\eqref{eq:fiber-example}. The trace fixes $d_3=40-d_1-d_2$. Only point 1 is a permutation of the original mask $(0,10,30)$. The plot shows inverse points, not branch maps over a neighborhood, and does not compare laws of two different matrices.}\label{fig:inverse-fiber}
\end{center}
This example isolates the local obstruction used in the main narrative. Equality of spectra for one mask permits genuine nonpermutation alternatives, so branch correspondence must be deduced from the joint support rather than presumed from a single inverse fiber.